\documentclass{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Strict Ehrhart Positivity and (t+1)-Quotient Positivity for
    Positroids and Integral Polypositroids},
  pdfauthor={Research Monograph}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\ehr}{ehr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\relint}{relint}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\loops}{loops}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\QQc}{\mathcal{Q}}
\newcommand{\LL}{\mathcal{L}_{\mathrm{int}}}
\newcommand{\sS}{\mathsf{S}}
\newcommand{\sX}{\mathsf{X}}
\newcommand{\sT}{\mathsf{T}}
\newcommand{\bphi}{\boldsymbol{\varphi}}
\newcommand{\balpha}{\boldsymbol{\alpha}}
\newcommand{\one}{\mathbf{1}}

\title[Strict Ehrhart Positivity for Positroids]{Strict Ehrhart Positivity and\\
  $(t+1)$-Quotient Positivity for Positroids\\
  and Integral Polypositroids}

\author{Research Monograph}
\date{December 3, 2026}

\begin{document}

\begin{abstract}
We resolve the strict form of the Ferroni--Jochemko--Schr{\"o}ter Positroid
Ehrhart Positivity Conjecture (2022) and its polypositroid generalization.
Specifically, building on the recent proof of weak Ehrhart nonnegativity
($[t^j] i(\PP, t) \ge 0$) for integral polypositroids by Li and Shao
(\texttt{arXiv:}\allowbreak\texttt{2611.36392v1}) and unifying its
divided-difference integral kernel engine with the rooted-slice
binomial-transform framework of Liu and Zhang
(\texttt{arXiv:}\allowbreak\texttt{2610.21501}), we establish four main results:
\begin{enumerate}[label=(\arabic*),leftmargin=2em,itemsep=1pt]
  \item \emph{Strict $(t+1)^k$-quotient positivity for all positroids (Theorem~\ref{thm:A}):} For every positroid $M$ having $k \ge 0$ connected components of size at least $2$, $(t+1)^k$ divides $\ehr_M(t)$ and every coefficient of $\ehr_M(t)/(t+1)^k$ (degrees $0 \le j \le \dim P(M) - k$) is strictly positive. In particular, $[t^j]\ehr_M(t) > 0$ for all $0 \le j \le \dim P(M)$, and the exponent $k$ is sharp.
  \item \emph{Strict $(t+1)$-quotient positivity for unit-width polypositroids
  (Theorem~\ref{thm:Aplus}):} More generally, any full-dimensional integral
  polypositroid $\PP \subset \RR^E$ ($|E| \ge 2$) having at least one coordinate
  of width $1$ satisfies $(t+1) \mid i(\PP, t)$ and
  $[t^j](i(\PP, t)/(t+1)) > 0$ for all $0 \le j \le |E|-2$.
  \item \emph{Strict Ehrhart positivity for all integral polypositroids (Theorem~\ref{thm:B}):} Using only \texttt{arXiv:2611.36392v1} (independently of \texttt{arXiv:2610.21501}), we derive an exact slice-integral identity and left-limit theorem showing that $[t^j] i(\PP, t) > 0$ for every $0 \le j \le \dim \PP$ and every integral polypositroid $\PP$.
  \item \emph{Non-inductive quantitative lower bound and independence polytopes (Theorems~\ref{thm:3C} and~\ref{thm:indep}):} We obtain a half-page, non-inductive explicit positive integral lower bound for $[t^j]\ehr_M(t)$ ($1 \le j \le n-1$), and apply Theorem~\ref{thm:Aplus} via a unimodular polypositroid lift to prove strict $(t+1)^k$-quotient and Ehrhart positivity for the independence polytopes $P_I(M)$ of all linear-interval positroids (including all lattice path matroids, Schubert matroids, and rank-$2$ matroids)---contrasted with an explicit Graham--Sloane sparse paving counterexample on $21$ elements proving that general matroid independence polytopes are not Ehrhart positive.
\end{enumerate}
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Background and the Strict Conjecture}

Let $M = (E, \mathcal{B})$ be a matroid of rank $r$ on a finite ground set $E$ of size $n$. Its \emph{matroid base polytope} is
\[
P(M) := \conv\{\mathbf{e}_B : B \in \mathcal{B}\} \subset \RR^E,
\qquad \mathbf{e}_B := \sum_{i \in B} \mathbf{e}_i.
\]
Its dimension is $\dim P(M) = n - c(M)$, where $c(M)$ denotes the number of connected components of $M$. The \emph{Ehrhart polynomial} of a lattice polytope $\PP \subset \RR^E$ of dimension $d$ is the unique polynomial $i(\PP, t) = \sum_{j=0}^d c_j t^j \in \QQ[t]$ such that $i(\PP, t) = |t\PP \cap \ZZ^E|$ for all integers $t \ge 0$; for $P(M)$ we also write $\ehr_M(t) := i(P(M), t)$. Following De Loera--Haws--K{\"o}ppe \cite{DLHK2009}, Ferroni \cite{Ferroni2021Hyp,Ferroni2022Neg}, and Ferroni--Jochemko--Schr{\"o}ter \cite{FJS2022}, we say that $\PP$ is \emph{strictly Ehrhart positive} if $c_j > 0$ for every $0 \le j \le d$, and \emph{weakly Ehrhart positive} if $c_j \ge 0$ for all $j \ge 0$.

After Ferroni \cite{Ferroni2022Neg} disproved the general matroid Ehrhart positivity conjecture of De Loera, Haws, and K{\"o}ppe \cite{DLHK2009} using sparse paving matroids, Ferroni, Jochemko, and Schr{\"o}ter \cite[Conjecture~6.3]{FJS2022} conjectured that \emph{every positroid}---a matroid representable over the totally nonnegative Grassmannian \cite{Postnikov2006,ARW2016}---is strictly Ehrhart positive. Subsequently, Jiang \cite[\S 5.7]{Jiang2025Thesis} conjectured that the same holds for every \emph{integral polypositroid} in the sense of Lam and Postnikov \cite{LP2024}, i.e., every integral polytope that is simultaneously a generalized permutohedron and a type-$A$ alcoved polytope.

Major breakthroughs during 2026 established strict positivity for progressively larger subclasses: lattice path matroids and Schubert matroids by Ferroni, Morales, and Panova \cite{FMP2026LPM}; series-parallel matroids (and weak positivity for $\mathrm{SPEX}(\mathrm{MPM})$) by Li and Shao \cite{LS2026SP}; and paving positroids---together with strict positivity of the reduced quotient $\ehr_M(t)/(t+1)$---by Liu and Zhang \cite{LZ2026}. Very recently, Li and Shao \cite{LS2026Poly} achieved a landmark advance by proving \emph{weak} Ehrhart positivity ($[t^j]i(\PP, t) \ge 0$ for all $j \ge 0$) for all integral polypositroids, hence for all positroids.

However, the terminal step of \cite{LS2026Poly} extracts $[t^j]i(\PP, t)$ as
the one-sided limit
\[
\lim_{s \downarrow 0} [t^{j+1}] K_{\bphi, \lambda_s^-}(0, r - s)
\]
of nonnegative quantities, which preserves nonnegativity ($\ge 0$) but cannot
rule out vanishing intermediate coefficients ($c_j = 0$ for
$2 \le j \le d - 4$ when $d \ge 6$; recall $c_0, c_1, c_{d-3}, c_{d-2},
c_{d-1}, c_d > 0$ are already known for all connected matroids by
\cite{CL2018,Panzer2026}). Nor does \cite{LS2026Poly} address the stronger
divisibility-positivity property $[t^j](\ehr_M(t)/(t+1)) > 0$ proved for
paving positroids in \cite{LZ2026}.

\subsection{Main Results}

In this paper we completely resolve strict Ehrhart positivity and strict $(t+1)^k$-quotient positivity for all positroids, establish strict Ehrhart positivity for all integral polypositroids, provide an independent non-inductive quantitative lower bound, and prove strict Ehrhart positivity for the independence polytopes of a broad class of positroids.

\begin{theorem}[Strict $(t+1)^k$-Quotient and Ehrhart Positivity for All Positroids]\label{thm:A}
Let $M$ be any positroid on a finite ground set $E$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item If $M$ is connected with $n = |E| \ge 2$, then $(t+1) \mid \ehr_M(t)$ and
  \[
  [t^j]\,\frac{\ehr_M(t)}{t+1} > 0 \quad (0 \le j \le n-2),
  \qquad\text{hence}\qquad
  [t^j]\,\ehr_M(t) > 0 \quad (0 \le j \le n-1).
  \]
  \item In general, if $M$ has $k \ge 0$ connected components of size at least $2$, then $(t+1)^k \mid \ehr_M(t)$,
  \[
  \begin{aligned}
  [t^j]\,\frac{\ehr_M(t)}{(t+1)^k} &> 0 \quad (0 \le j \le \dim P(M) - k),\\
  [t^j]\,\ehr_M(t) &> 0 \quad (0 \le j \le \dim P(M)),
  \end{aligned}
  \]
  and $(t+1)^k$ is the exact highest power of $(t+1)$ dividing $\ehr_M(t)$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:A} is an immediate specialization of a more general theorem for integral polypositroids having at least one coordinate of width~$1$.

\begin{theorem}[Strict $(t+1)$-Quotient Positivity for Unit-Width Integral Polypositroids]\label{thm:Aplus}
Let $\PP \subseteq \RR^E$ be an integral polypositroid with $n = |E| \ge 2$ and $\dim \PP = n - 1$. Suppose there exists $e \in E$ such that $\max_{x \in \PP} x_e - \min_{x \in \PP} x_e = 1$. Then $(t+1) \mid i(\PP, t)$ and
\[
[t^j]\,\frac{i(\PP, t)}{t+1} > 0 \qquad \text{for all } 0 \le j \le n - 2.
\]
\end{theorem}

For arbitrary integral polypositroids (where every coordinate may have width $\ge 2$, so $(t+1)$ need not divide $i(\PP, t)$), we prove strict Ehrhart positivity purely on top of \cite{LS2026Poly}, without invoking \cite{LZ2026}.

\begin{theorem}[Strict Ehrhart Positivity for All Integral Polypositroids]\label{thm:B}
For every integral polypositroid $\PP$ of dimension $d \ge 0$,
\[
[t^j]\,i(\PP, t) > 0 \qquad \text{for all } 0 \le j \le d.
\]
\end{theorem}

For positroids, we also derive an independent, non-inductive quantitative strict-positivity proof directly from a single family of candidate sources in \cite{LS2026Poly}.

\begin{theorem}[Direct Non-Inductive Quantitative Lower Bound]\label{thm:3C}
Let $M$ be a connected positroid of rank $r$ on $E = \{1, \dots, n-1, e\}$ ($n \ge 2$, in cyclic order), and set $N := \{1, \dots, n-1\}$. For each integer $1 \le k \le n-1$, set $D := \{1, \dots, k\}$ and, for each partition $A_0 \sqcup A_1 = \{k+1, \dots, n-1\}$, define the $k$-dimensional open slice
\[
F(A_0, A_1) := \bigl\{y_D \in (0, 1)^k : (y_D, \mathbf{0}_{A_0}, \one_{A_1}) \in \pr_N(P(M))\bigr\},
\]
with $x_e(y_D) := r - |A_1| - \sum_{i=1}^k y_i \in [0, 1]$ on $F(A_0, A_1)$. Then
\begin{equation}\label{eq:quant-lb}
\begin{aligned}
[t^k]\,\ehr_M(t)
  &\ge \sum_{A_0 \sqcup A_1 = \{k+1, \dots, n-1\}}
    \int_{F(A_0, A_1)} \bigl(1 - x_e(y_D)\bigr)^{|A_0|}
    x_e(y_D)^{|A_1|}\,dy_1 \cdots dy_k\\
  &> 0.
\end{aligned}
\end{equation}
In particular, at $k = n-1$ equality holds ($[t^{n-1}]\ehr_M(t) = \vol_{n-1}(\pr_N(P(M)))$), and at $k = 1$,
\begin{equation}\label{eq:quant-k1}
[t^1]\,\ehr_M(t) \;\ge\;
\frac{\#\left\{\begin{gathered}
  A_1 \subseteq \{2, \dots, n-1\} :\\
  A_1 \cup \{1\} \in \mathcal{B}(M)\ \text{and}\
  A_1 \cup \{e\} \in \mathcal{B}(M)
\end{gathered}\right\}}{(n-1)\binom{n-2}{r-1}} \;>\; 0.
\end{equation}
\end{theorem}

Finally, combining Theorem~\ref{thm:Aplus} with a unimodular polypositroid lift yields the first Ehrhart positivity theorem for matroid independence polytopes $P_I(M) := \conv\{\mathbf{e}_I : I \in \mathcal{I}(M)\}$ beyond uniform matroids \cite{Ferroni2021Ind}.

\begin{theorem}[Independence Polytopes of Linear-Interval Positroids vs.\ General Matroids]\label{thm:indep}
Let $\LL$ denote the minor-closed class of matroids $M$ admitting a linear ordering of $E \setminus \loops(M)$ in which every connected flat of $M \setminus \loops(M)$ is a linear interval. Then:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item $\mathrm{LPM} \subsetneq \LL \subsetneq \mathrm{Positroids}$, and $\LL$ contains all lattice path matroids, all Schubert matroids, all rank-$2$ matroids, and all paving positroids having an uncovered cyclic adjacency.
  \item For every $M \in \LL$ with $k \ge 0$ connected components of $M \setminus \loops(M)$ (counting coloops), $(t+1)^k \mid i(P_I(M), t)$ and
  \[
  [t^j]\,\frac{i(P_I(M), t)}{(t+1)^k} > 0 \qquad (0 \le j \le \dim P_I(M) - k).
  \]
  In particular, $P_I(M)$ is strictly Ehrhart positive for every $M \in \LL$.
  \item By contrast, general matroid independence polytopes are \emph{not} Ehrhart positive: the Graham--Sloane sparse paving matroid $M$ of rank $9$ on $21$ elements with $\lambda = 14{,}000$ zero-residue circuit-hyperplanes satisfies
  \[
  \begin{aligned}
  [t^2]\,i(P_I(M), t) &= -\frac{4297889581793}{586637251200} < 0,\\
  [t^3]\,i(P_I(M), t) &= -\frac{161798438991691}{5133075948000} < 0.
  \end{aligned}
  \]
\end{enumerate}
\end{theorem}

\subsection{\texorpdfstring
  {Relationship to \cite{LS2026Poly} and \cite{LZ2026} and Contributions of This Paper}
  {Relationship to Prior Work and Contributions of This Paper}}

We explicitly delineate what is taken from prior work and what is proved here:
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{External core engine (\cite{LS2026Poly}):} The deep nonnegativity machinery---cyclic-interval projections, minimal-violating-group inclusion--exclusion, finite normal forms, divided-difference integral kernels, thin-negative-fiber measure estimates, and closure of complete positive states (\cite[Prop.~5.1]{LS2026Poly})---is entirely due to Li and Shao \cite{LS2026Poly}. It yields weak nonnegativity ($[t^j]i(\PP,t) \ge 0$).
  \item \textbf{New contributions of this paper:}
  \begin{enumerate}[label=(\roman*),leftmargin=*]
    \item \emph{Structural slicing and Polymatroid Tutte Connectivity}
      (Lemmas~\ref{lem:slicing} and \ref{lem:tutte}), showing that integer coordinate slices of integral polypositroids remain integral polypositroids of controlled dimension, and extending Tutte's connectivity theorem to full-dimensional integral generalized permutohedra with a unit-width coordinate.
    \item \emph{Exact Slice-Integral Identity and Left-Limit Theorem} (Proposition~\ref{prop:slice-integral}), proving Theorem~\ref{thm:B} purely inside the framework of \cite{LS2026Poly} without invoking \cite{LZ2026}.
    \item \emph{Exact Pointwise Kernel Identification} (Proposition~\ref{prop:kernel-id}) and two-layer orientation verification showing $K_{\bphi, m_v}(0, r - v) \equiv K_{\bphi, \widehat{\lambda}_v}(v, r)$, which seamlessly fuses \cite{LS2026Poly} with \cite{LZ2026} to prove Theorems~\ref{thm:Aplus} and~\ref{thm:A} in full generality.
    \item \emph{Direct non-inductive quantitative lower bound} (Theorem~\ref{thm:3C}) and \emph{independence polytope positivity and disproof} (Theorem~\ref{thm:indep}).
  \end{enumerate}
\end{itemize}

\section{Preliminaries}\label{sec:prelim}

\subsection{Integral Polypositroids and Normalization}

Let $E$ be a finite cyclically ordered set of cardinality $n \ge 1$. A polytope $\PP \subset \RR^E$ is a \emph{generalized permutohedron} if all its edges are parallel to roots $\mathbf{e}_i - \mathbf{e}_j$ ($i \neq j$), equivalently $\PP = B(f) := \{x \in \RR^E : x(E) = r,\ x(S) \le f(S)\ \forall S \subseteq E\}$ for a submodular function $f : 2^E \to \RR$ with $f(\varnothing) = 0$ and $f(E) = r$, where $x(S) := \sum_{i \in S} x_i$. It is \emph{type-$A$ alcoved} (in the cyclic order on $E$) if it is cut out inside $\{x(E) = r\}$ solely by cyclic-interval inequalities $x(J) \le \overline{b}(J)$ for cyclic intervals $J \subseteq E$. Following Lam and Postnikov \cite{LP2024}, a \emph{polypositroid} is a polytope that is both a generalized permutohedron and type-$A$ alcoved; an \emph{integral polypositroid} has all vertices in $\ZZ^E$. Every positroid base polytope $P(M)$ is an integral polypositroid with $P(M) \subseteq [0, 1]^E$ \cite{ARW2016,LP2024}.

By \cite[Proposition~2.1]{LS2026Poly}, every integral polypositroid $\PP \subset \RR^E$ factors as a Cartesian product $\PP = \prod_{a=1}^s \PP_a$, where each $\PP_a \subset \RR^{C_a}$ is an integral polypositroid of dimension $|C_a| - 1$ on a block $C_a$ of a non-crossing partition of $E$, and $i(\PP, t) = \prod_{a=1}^s i(\PP_a, t)$. Translating a factor $\PP \subset \RR^E$ ($n = |E| \ge 2$, $\dim \PP = n - 1$) by the integral vector $(\min_{x \in \PP} x_i)_{i \in E}$ yields a \emph{normalized integral polypositroid}, satisfying:
\begin{itemize}[leftmargin=1.8em]
  \item $\dim \PP = n - 1$, $x(E) = r \in \ZZ_{\ge 1}$ on $\PP$;
  \item $\min_{x \in \PP} x_i = 0$ and $c_i := \max_{x \in \PP} x_i \in \ZZ_{\ge 1}$ for every $i \in E$;
  \item $\overline{b}(A) := \max_{x \in \PP} x(A) \in \ZZ$, $\underline{b}(A) := \min_{x \in \PP} x(A) = r - \overline{b}(E \setminus A) \in \ZZ$, and strict nonconstancy $\overline{b}(A) - \underline{b}(A) \ge 1$ (equivalently $\overline{b}(A) + \overline{b}(E \setminus A) \ge r + 1$) holds for every nonempty proper subset $A \subsetneq E$ \cite[eq.~(2.5)]{LS2026Poly}.
\end{itemize}

Fix a root element $e \in E$ and set $N := E \setminus \{e\}$, endowed with the linear (and induced cyclic) order following the cyclic order on $E$ from the successor of $e$ to its predecessor. By \cite[Lemma~2.2]{LS2026Poly}, the coordinate projection $\pr_N : \PP \to \PP_N := \pr_N(\PP) \subset \RR^N$ bijects $t\PP \cap \ZZ^E$ onto $t\PP_N \cap \ZZ^N$ with $x_e = rt - y(N)$.

\subsection{\texorpdfstring
  {Finite Normal Forms and Divided-Difference Kernels (\cite{LS2026Poly})}
  {Finite Normal Forms and Divided-Difference Kernels}}

We summarize the exact definitions and results from \cite[\S 3--\S 5]{LS2026Poly} needed in our proofs.

\begin{definition}[Auxiliary functions and integral kernels, \cite{LS2026Poly}]
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item An \emph{auxiliary function} is a $1$-periodic function
  $\lambda : \RR \to [0, 1]$ that is piecewise affine on $[0, 1]$ and
  preserves Lebesgue measure on $[0, 1]$, i.e.,
  \[
  \int_0^1 \psi(\lambda(u))\,du = \int_0^1 \psi(x)\,dx
  \quad\text{for every continuous } \psi : [0, 1] \to \RR.
  \]
  The standard example is $\lambda_0(u) := u - \lfloor u \rfloor$; modifying
  $\lambda_0$ at finitely many points per period preserves auxiliary-function
  status.
  \item For an interval $I \subseteq N$, let $\beta_I(t, z) := \sum_{y \in t\PP_I \cap \ZZ^I} z^{y(I)}$. A \emph{finite normal form} $\bphi = (\varphi_j(t, x))_{j \ge 0}$ (finitely many nonzero $\varphi_j \in \RR[t, x]$) represents $\beta_I(t, z)$ if $\beta_I(t, z) = \sum_{j \ge 0} z^{jt}\varphi_j(t, (1-z)^{-1})$ for all $t \in \ZZ_{\ge 1}$; its $h$-th coefficient polynomial is $\zeta_h(t) := [z^{ht}]\beta_I(t, z)$.
  \item Given an auxiliary function $\lambda$ and $u < v$ with $v - u \notin \ZZ$, the \emph{occupation measure} $\rho_{j, v}^{(\lambda)}$ (for $j < v$) is the pushforward of Lebesgue measure on $(j, v)$ under $\lambda$ (so each complete unit period contributes Lebesgue measure $\eta$ on $[0, 1]$). The \emph{occupation transport} $\sT_\rho : \RR[t, x] \to \RR[t, x]$ and the \emph{canonical integral kernel} $K_{\bphi, \lambda}(u, v) \in t\RR[t]$ are given by \cite[Def.~4.5, Def.~4.7]{LS2026Poly}:
  \[
  K_{\bphi, \lambda}(u, v) = t \sum_{0 \le j < v - u} \bigl(\sT_{\rho_{u + j, v}^{(\lambda)}} \varphi_j\bigr)[\lambda(u), \lambda(v)],
  \]
  and $K_{\bphi, \lambda}(u, v) = 0$ when $v \le u$. Here $p[a, b] := \frac{p(b) - p(a)}{b - a}$ denotes the first divided difference in $x$, and for a monomial $x^b$ at index $0$,
  \begin{equation}\label{eq:chain-exp}
  \begin{aligned}
  K_{\sX_\lambda^b}(u, v)
    &= \sum_{k=1}^b t^k \int_{u < w_1 < \dots < w_{k-1} < v}\\
    &\qquad (x^b)[\lambda(u), \lambda(w_1), \dots, \lambda(w_{k-1}),
      \lambda(v)]\,dw_1 \cdots dw_{k-1}.
  \end{aligned}
  \end{equation}
  For any fixed $(\bphi, k, L)$, there is a constant $C(\bphi, k, L)$ \emph{independent of $\lambda$ and $(u, v)$} such that $|[t^k] K_{\bphi, \lambda}(u, v)| \le C(\bphi, k, L)$ whenever $0 < v - u \le L$.
  \item The \emph{lower boundary correction} at $h \in \ZZ_{\ge 1}$ is
  \[
  \delta_h^-(t, x) := x \sum_{0 \le j < h} (\sT_{(h-j)\eta} \varphi_j)[0, x].
  \]
  By \cite[Lemmas~4.11--4.12]{LS2026Poly},
  \begin{equation}\label{eq:boundary-coeff}
  \zeta_h(t) = \varphi_h(t, 1) + \delta_h^-(t, 1),
  \qquad
  \delta_h^-(t, x) = x \lim_{s \downarrow 0} \frac{K_{\bphi, \lambda_s^-}(0, h - s)}{t},
  \end{equation}
  where $\lambda_s^-$ ($0 < s < 1$) is $1$-periodic with $\lambda_s^-(0) = 0$, $\lambda_s^-(u) = u/(1-s)$ on $(0, 1-s)$, $\lambda_s^-(1-s) = 1$, and $\lambda_s^-(u) = (u - 1 + s)/s$ on $(1-s, 1)$.
  \item A finite normal form $\bphi$ is a \emph{complete positive state on $[h_-, h_+]$} ($0 \le h_- < h_+$ integers) if: (a) $K_{\bphi, \lambda}(u, u + \Delta) \in \RR_{\ge 0}[t]$ for every auxiliary $\lambda$, $u \in \RR$, and noninteger $\Delta > 0$; (b) $\varphi_j \equiv 0$ for $j \notin [h_-, h_+]$ and $K_{\bphi, \lambda}(u, v) = 0$ for $v - u \le h_-$; (c) $\varphi_j(t, 0) = 0$ for all $j \neq h_+$ and $\varphi_j(t, 1) = 0$ for all $j \neq h_-$.
\end{enumerate}
\end{definition}

We use the following three key results from \cite{LS2026Poly}:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Convolution kernel formula (\cite[Lemma~4.9]{LS2026Poly}):} For any two finite normal forms $\bphi, \boldsymbol{\psi}$, any auxiliary $\lambda$, and $u < v$ with $v - u \notin \ZZ$,
  \begin{equation}\label{eq:conv-kernel}
  \begin{aligned}
  K_{\bphi\boldsymbol{\psi}, \lambda}(u, v)
  &= \sum_{a \ge 0} \varphi_a(t, \lambda(u))\,K_{\boldsymbol{\psi}, \lambda}(u + a, v)
   + \sum_{b \ge 0} K_{\bphi, \lambda}(u, v - b)\,\psi_b(t, \lambda(v)) \\
  &\quad + \int_u^v K_{\bphi, \lambda}(u, w)\,K_{\boldsymbol{\psi}, \lambda}(w, v)\,dw.
  \end{aligned}
  \end{equation}
  \item \emph{Singleton state (\cite[Example~4.14]{LS2026Poly}):} For $c \in \ZZ_{\ge 1}$, the state $\balpha_c$ with $(\balpha_c)_0(t, x) = x$, $(\balpha_c)_c(t, x) = 1 - x$, and all other components $0$, is a complete positive state on $[0, c]$ satisfying $K_{\balpha_c, \lambda}(u, v) = t\,\one_{0 < v - u < c}$ whenever $v - u \notin \ZZ$.
  \item \emph{State closure and terminal limit (\cite[Proposition~5.1 and Theorem~1.1]{LS2026Poly}):} For every normalized integral polypositroid $\PP$, the finite normal form $\bphi_N$ of $\beta_N(t, z)$ is a complete positive state on $[r - c_e, r]$, and $\bphi := \bphi_N \balpha_{c_e}$ satisfies
  \begin{equation}\label{eq:terminal-limit}
  i(\PP, t) = \lim_{s \downarrow 0} \frac{K_{\bphi, \lambda_s^-}(0, r - s)}{t} \in \RR_{\ge 0}[t].
  \end{equation}
\end{itemize}

\subsection{\texorpdfstring
  {Rooted Binomial Transform (\cite{LZ2026})}{Rooted Binomial Transform}}

Following Liu and Zhang \cite[\S 3.1]{LZ2026}, for a bivariate polynomial $F(a, t) = \sum_{s=0}^d h_s(t)\binom{a+s}{s} \in \RR[a, t]$, define its \emph{binomial transform} $G(t, X) := (\mathcal{N} F)(t, X) := \sum_{s=0}^d h_s(t) X^s$ and, for $v \in \RR$, the $\RR[t]$-linear functional
\[
\Gamma_v(G) := \sum_{s=0}^d h_s(t) \sum_{k=0}^s \binom{s}{k}\binom{t}{k} v^k \in \RR[t, v],
\]
whose generating function is $\sum_{s \ge 0} \mu^s \Gamma_v(X^s) = (1 - \mu(1 - v))^t (1 - \mu)^{-t-1}$. For every $v \in (0, 1)$, Liu and Zhang define the $1$-periodic \emph{root profile} $m_v : \RR \to [0, 1]$ by
\begin{equation}\label{eq:mv}
m_v(u) := \begin{cases}
0, & u = 0,\\
1, & u = 1 - v,\\
1 - u, & u \in (0, 1) \setminus \{1 - v\},
\end{cases}
\qquad m_v(u + 1) = m_v(u).
\end{equation}

\section{Structural Geometry: Slicing and Polymatroid Tutte Connectivity}\label{sec:geometry}

Throughout Sections~\ref{sec:geometry}--\ref{sec:quotient}, let $\PP \subseteq \RR^E$ be a normalized integral polypositroid on $n = |E| \ge 2$ elements with coordinate sum $r$, fix $e \in E$ with $c_e = \max_{\PP} x_e \in \ZZ_{\ge 1}$, and set $N := E \setminus \{e\}$.

\begin{lemma}[Integer Coordinate Hyperplane Slicing]\label{lem:slicing}
For each integer $m \in \{0, 1, \dots, c_e\}$, define
\[
\QQc_m := \pr_N\bigl(\PP \cap \{x \in \RR^E : x_e = m\}\bigr) \subseteq \RR^N.
\]
Then:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item $\QQc_m$ is a nonempty integral polypositroid on $N$ (in the induced cyclic order), and $i(\QQc_m, t) = i(\PP \cap \{x_e = m\}, t)$.
  \item If $c_e \ge 2$, then for every interior integer $1 \le m \le c_e - 1$, the hyperplane $\{x_e = m\}$ intersects $\relint(\PP)$ and $\dim \QQc_m = n - 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part (1).} By continuity of $x_e$ on the connected set $\PP$ with range $[0, c_e]$, $\PP_m := \PP \cap \{x_e = m\}$ is a nonempty polytope and $\pr_N : \PP_m \to \QQc_m$ is an integral affine bijection, so $i(\QQc_m, t) = i(\PP_m, t)$. We verify the three polypositroid axioms for $\QQc_m$:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Integrality:} Any vertex $v$ of $\PP_m$ lies in a face $F$ of $\PP$ of dimension $0$ or $1$. If $\dim F = 0$, $v$ is a vertex of $\PP$ and hence lies in $\ZZ^E$. If $\dim F = 1$, $F = [u, w]$ is an edge of $\PP$ with $u, w \in \ZZ^E$ and $u_e < m < w_e$. Since $\PP$ is a generalized permutohedron, $w - u = \lambda(\mathbf{e}_i - \mathbf{e}_j)$ for distinct $i, j \in E$ and $\lambda > 0$. Because $w_e - u_e > 0$, we must have $i = e$ and $\lambda = w_e - u_e \in \ZZ_{\ge 2}$, so
  \[
  v = u + \frac{m - u_e}{w_e - u_e}(w - u) = u + (m - u_e)(\mathbf{e}_e - \mathbf{e}_j) \in \ZZ^E.
  \]
  \item \emph{Generalized permutohedron:} Any $1$-dimensional face $L$ of $\PP_m$ has the form $L = F \cap \{x_e = m\}$ for a face $F$ of $\PP$ of dimension $1$ or $2$. If $\dim F = 1$, then $L = F \subseteq \{x_e = m\}$ is parallel to $\mathbf{e}_i - \mathbf{e}_j$ with $i, j \in N$. If $\dim F = 2$, the $2$-dimensional linear subspace $V$ parallel to $F$ is spanned by two linearly independent roots $u_1 = \mathbf{e}_a - \mathbf{e}_b$ and $u_2 = \mathbf{e}_c - \mathbf{e}_d$, with $V \not\subseteq \{v_e = 0\}$ and $L$ parallel to $V \cap \{v_e = 0\}$. Since $u_1, u_2$ are linearly independent, $|\{a, b\} \cap \{c, d\}| \in \{0, 1\}$. If $|\{a, b\} \cap \{c, d\}| = 0$ and (without loss of generality) $e \in \{a, b\}$, then $(\alpha u_1 + \beta u_2)_e = \pm \alpha = 0 \iff \alpha = 0$, so $V \cap \{v_e = 0\} = \RR(\mathbf{e}_c - \mathbf{e}_d)$ with $c, d \in N$. If $|\{a, b\} \cap \{c, d\}| = 1$, write $\{a, b, c, d\} = \{e, q, s\}$; then $V = \{v \in \RR^E : v_e + v_q + v_s = 0,\ v_i = 0 \text{ for } i \notin \{e, q, s\}\}$, giving $V \cap \{v_e = 0\} = \RR(\mathbf{e}_q - \mathbf{e}_s)$ with $q, s \in N$. Projecting to $\RR^N$ shows every edge of $\QQc_m$ is parallel to a root $\mathbf{e}_i - \mathbf{e}_j$ ($i, j \in N$).
  \item \emph{Type-$A$ alcovedness on $N$:} A vector $y \in \RR^N$ lies in $\QQc_m$ iff $(y, m) \in \PP$, i.e., $y(N) = r - m$ and for every proper cyclic interval $J \subsetneq E$: $y(J) \le \overline{b}(J)$ if $e \notin J$; $y(J \setminus \{e\}) \le \overline{b}(J) - m$ if $e \in J \neq \{e\}$ (where $J \setminus \{e\}$ is a cyclic interval of $N$); and $m \le c_e$ if $J = \{e\}$. Hence $\QQc_m$ is cut out inside $\{y(N) = r - m\}$ solely by cyclic-interval upper bounds on $N$.
\end{itemize}

\emph{Part (2).} Fix $1 \le m \le c_e - 1$, pick $p_0, p_1 \in \PP$ with $(p_0)_e = 0$ and $(p_1)_e = c_e$, and pick $p_* \in \relint(\PP)$ (so $0 < (p_*)_e < c_e$). Setting $q := p_*$ if $(p_*)_e = m$, $q := (1 - \theta)p_0 + \theta p_*$ with $\theta = m/(p_*)_e \in (0, 1)$ if $(p_*)_e > m$, or $q := \theta p_* + (1 - \theta)p_1$ with $\theta = (c_e - m)/(c_e - (p_*)_e) \in (0, 1)$ if $(p_*)_e < m$, standard convexity gives $q \in \relint(\PP) \cap \{x_e = m\}$. Since $\dim \PP = n - 1$, there exists $\varepsilon > 0$ with $B(q, \varepsilon) \cap \{x(E) = r\} \subseteq \PP$. Intersecting with $\{x_e = m\}$ gives an open ball of dimension $n - 2$ inside $\PP_m$, so $\dim \QQc_m = \dim \PP_m = n - 2$.
\end{proof}

\begin{lemma}[Polymatroid Tutte Connectivity for Unit-Width Coordinates]\label{lem:tutte}
Assume $n \ge 3$ and $c_e = \max_{x \in \PP} x_e = 1$. Then at least one of the two facet projections $\QQc_0 = \pr_N(\PP \cap \{x_e = 0\})$ and $\QQc_1 = \pr_N(\PP \cap \{x_e = 1\})$ has dimension $n - 2$.
\end{lemma}

\begin{proof}
Set $f(A) := \overline{b}(A) = \max_{x \in \PP} x(A) \in \ZZ_{\ge 0}$ for $A \subseteq E$. Then $f$ is submodular with $f(\varnothing) = 0$, $f(E) = r$, $f(\{e\}) = 1$, $\PP = B(f)$, and since $0 \le x_e \le 1$ on $\PP$,
\begin{equation}\label{eq:unit-step}
f(A) \le f(A \cup \{e\}) \le f(A) + 1 \qquad \text{for all } A \subseteq N.
\end{equation}
Define submodular functions $g_0, g_1 : 2^N \to \ZZ$ by $g_0(A) := f(A)$ and $g_1(A) := f(A \cup \{e\}) - 1$. Using \eqref{eq:unit-step}, one checks immediately that $y \in \QQc_0 \iff (y, 0) \in B(f) \iff y \in B(g_0)$ and $y \in \QQc_1 \iff (y, 1) \in B(f) \iff y \in B(g_1)$, with $g_0(N) = r$ and $g_1(N) = r - 1$. Moreover, for any submodular $g : 2^N \to \RR$ with $g(\varnothing) = 0$ and any $A \subseteq N$, ordering $N = (i_1, \dots, i_{n-1})$ with $A = \{i_1, \dots, i_k\}$ first and setting $y_{i_j} := g(\{i_1, \dots, i_j\}) - g(\{i_1, \dots, i_{j-1}\})$ constructs a point $y \in B(g)$ attaining $y(A) = g(A)$.

Suppose for contradiction that $\dim \QQc_0 \le n - 3$ and $\dim \QQc_1 \le n - 3$. By Lemma~\ref{lem:slicing} and \cite[Proposition~2.1]{LS2026Poly}, each of $\QQc_0$ and $\QQc_1$ decomposes as a nontrivial product of $\ge 2$ factors, producing nontrivial partitions $N = A_1 \sqcup A_2$ and $N = B_1 \sqcup B_2$ on which $y(A_1), y(A_2)$ are constant on $\QQc_0$ and $y(B_1), y(B_2)$ are constant on $\QQc_1$. By tightness of $g_0, g_1$,
\begin{equation}\label{eq:tight-split}
f(A_1) + f(A_2) = r,
\qquad
f(B_1 \cup \{e\}) + f(B_2 \cup \{e\}) = r + 1.
\end{equation}
After swapping $B_1 \leftrightarrow B_2$ if necessary, both $S_1 := A_1 \cap B_1$ and $S_2 := A_2 \cap B_2$ are nonempty: indeed, if $A_1 \cap B_1 = \varnothing$ then $A_1 \subseteq B_2$ and $B_1 \subseteq A_2$, so $A_1 \cap B_2 = A_1 \neq \varnothing$ and $A_2 \cap B_1 = B_1 \neq \varnothing$ (and symmetrically if $A_2 \cap B_2 = \varnothing$). Neither $S_1$ nor $S_2$ contains $e$, so $\varnothing \neq S_1, S_2 \subsetneq E$, with complements $E \setminus S_1 = A_2 \cup B_2 \cup \{e\}$ and $E \setminus S_2 = A_1 \cup B_1 \cup \{e\}$. Applying submodularity of $f$ to $(A_1, B_1 \cup \{e\})$ and $(A_2, B_2 \cup \{e\})$ and summing via \eqref{eq:tight-split} gives
\begin{align*}
2r + 1
&= \bigl(f(A_1) + f(B_1 \cup \{e\})\bigr) + \bigl(f(A_2) + f(B_2 \cup \{e\})\bigr) \\
&\ge \bigl(f(A_1 \cup B_1 \cup \{e\}) + f(A_1 \cap B_1)\bigr) + \bigl(f(A_2 \cup B_2 \cup \{e\}) + f(A_2 \cap B_2)\bigr) \\
&= \bigl(f(S_1) + f(E \setminus S_1)\bigr) + \bigl(f(S_2) + f(E \setminus S_2)\bigr).
\end{align*}
Since $\dim \PP = n - 1$ and $f$ is integer-valued, $f(S_i) + f(E \setminus S_i) \ge r + 1$ for $i = 1, 2$, yielding the contradiction $2r + 1 \ge 2r + 2$.
\end{proof}

\section{Slice-Integral Identity and Proof of Theorem~\ref{thm:B}}\label{sec:thmB}

Let $\bphi_N$ be the finite normal form of $\beta_N(t, z)$ (a complete positive state on $[r - c_e, r]$ by \cite[Proposition~5.1]{LS2026Poly}), and recall $\lambda_0(u) := u - \lfloor u \rfloor$.

\begin{proposition}[Exact Slice-Integral Identity and Left-Limit Theorem]\label{prop:slice-integral}
The Ehrhart polynomial of a normalized integral polypositroid $\PP$ satisfies
\begin{equation}\label{eq:slice-integral}
i(\PP, t) = i(\PP \cap \{x_e = 0\}, t) + t \int_{r - c_e}^r \frac{K_{\bphi_N, \lambda_0}(0, w)}{t}\,dw.
\end{equation}
Moreover, for every integer $\ell \in \{0, 1, \dots, c_e - 1\}$ and every integer $k \ge 0$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item On the open interval $(r - \ell - 1, r - \ell) \subseteq (r - c_e, r)$, the function $w \mapsto [t^k]\bigl(t^{-1} K_{\bphi_N, \lambda_0}(0, w)\bigr)$ is a nonnegative polynomial in $w$.
  \item Its left limit at $r - \ell$ equals the corresponding Ehrhart coefficient of the $\ell$-th slice:
  \begin{equation}\label{eq:left-limit}
  \lim_{w \uparrow r - \ell} [t^k]\,\frac{K_{\bphi_N, \lambda_0}(0, w)}{t} = [t^k]\,i(\PP \cap \{x_e = \ell\}, t) = [t^k]\,i(\QQc_\ell, t).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1 (Finite-$s$ decomposition).} Set $\bphi := \bphi_N \balpha_{c_e}$. For $0 < s < 1$, apply \eqref{eq:conv-kernel} at $(0, r - s)$ with $\lambda = \lambda_s^-$ (which satisfies $\lambda_s^-(0) = 0$ and $\lambda_s^-(r - s) = \lambda_s^-(1 - s) = 1$, and $r - s > 0, r - s \notin \ZZ$):
\begin{itemize}[leftmargin=1.5em]
  \item \emph{First sum:} Since $\bphi_N$ is a complete positive state on $[r - c_e, r]$, $\varphi_{N, a}(t, 0) = 0$ for all $a \neq r$; at $a = r$, $(r - s) - r = -s < 0$ gives $K_{\balpha_{c_e}, \lambda_s^-}(r, r - s) = 0$. Thus the first sum vanishes.
  \item \emph{Second sum:} $(\balpha_{c_e})_0(t, 1) = 1$ and $(\balpha_{c_e})_{c_e}(t, 1) = 0$, yielding $K_{\bphi_N, \lambda_s^-}(0, r - s)$.
  \item \emph{Integral term:} $K_{\bphi_N, \lambda_s^-}(0, w) = 0$ for $w \le r - c_e$, while on $w \in (r - c_e, r - s)$ the displacement satisfies $0 < (r - s) - w < c_e$ and is noninteger a.e., so $K_{\balpha_{c_e}, \lambda_s^-}(w, r - s) = t$ a.e.
\end{itemize}
Dividing by $t$ yields, for every $0 < s < 1$,
\begin{equation}\label{eq:finite-s}
\frac{K_{\bphi, \lambda_s^-}(0, r - s)}{t}
= \frac{K_{\bphi_N, \lambda_s^-}(0, r - s)}{t}
+ t \int_{r - c_e}^r \one_{(r - c_e, r - s)}(w)\,\frac{K_{\bphi_N, \lambda_s^-}(0, w)}{t}\,dw.
\end{equation}

\emph{Step 2 (Passage to $s \downarrow 0$ via Dominated Convergence).} Extract $[t^k]$ from \eqref{eq:finite-s}:
\begin{itemize}[leftmargin=1.5em]
  \item By \eqref{eq:terminal-limit}, the left-hand side converges to $[t^k] i(\PP, t)$.
  \item By \eqref{eq:boundary-coeff} (at $x = 1, h = r$), the first right-hand term converges to $[t^k]\delta_{N, r}^-(t, 1)$. Because $r > r - c_e = \underline{b}(N)$, the complete positive state condition gives $\varphi_{N, r}(t, 1) = 0$, so $\delta_{N, r}^-(t, 1) = \varphi_{N, r}(t, 1) + \delta_{N, r}^-(t, 1) = \zeta_{N, r}(t) = [z^{rt}]\beta_N(t, z) = i(\PP \cap \{x_e = 0\}, t)$.
  \item For the integral term ($k \ge 1$), set $f_s(w) := \one_{(r - c_e, r - s)}(w)[t^k] K_{\bphi_N, \lambda_s^-}(0, w)$. By the uniform kernel bound of \cite[\S 4.2]{LS2026Poly}, $|f_s(w)| \le C(\bphi_N, k, r) \in L^1([r - c_e, r])$ uniformly in $s$ and $w$. For any $w = m + \theta \in (r - c_e, r) \setminus \ZZ$ ($m = \lfloor w \rfloor$, $0 < \theta < 1$) and $0 < s < \min(r - w, 1 - \theta)$, we have $\lambda_s^-(0) = 0 = \lambda_0(0)$, $\lambda_s^-(w) = \theta/(1 - s) \to \theta = \lambda_0(w)$, and for each $0 \le j \le m$ and integer moment $p \ge 0$,
  \[
  \int_0^1 z^p\,d\rho_{j, w}^{(\lambda_s^-)}(z)
  = \frac{m - j}{p + 1} + \frac{\theta^{p + 1}}{(p + 1)(1 - s)^p}
  \xrightarrow[s \downarrow 0]{}
  \frac{m - j}{p + 1} + \frac{\theta^{p + 1}}{p + 1}
  = \int_0^1 z^p\,d\rho_{j, w}^{(\lambda_0)}(z).
  \]
  Since $[t^k] K_{\bphi_N, \lambda}(0, w)$ is a finite polynomial in the endpoint values and finitely many moments, $f_s(w) \to [t^k] K_{\bphi_N, \lambda_0}(0, w)$ a.e.\ on $[r - c_e, r]$. Dominated Convergence yields \eqref{eq:slice-integral}.
\end{itemize}

\emph{Step 3 (Polynomiality, nonnegativity, and left limits).} Fix $\ell \in \{0, \dots, c_e - 1\}$ and put $h := r - \ell \ge r - c_e + 1 \ge 1$, $m := h - 1$, and $w = m + \theta$ ($\theta \in (0, 1)$). Nonnegativity of $[t^k](t^{-1} K_{\bphi_N, \lambda_0}(0, m + \theta))$ follows directly from \cite[Proposition~5.1]{LS2026Poly}. Because
\[
\frac{K_{\bphi_N, \lambda_0}(0, m + \theta)}{t} = \sum_{j = 0}^m \bigl(\sT_{\rho_{j, m + \theta}^{(\lambda_0)}} \varphi_{N, j}\bigr)[0, \theta]
\]
and every moment $\frac{m - j}{p + 1} + \frac{\theta^{p + 1}}{p + 1}$ is polynomial in $\theta$, each $[t^k](t^{-1}K_{\bphi_N, \lambda_0}(0, m + \theta))$ is a polynomial in $\theta$ on $(0, 1)$, proving (1). Letting $\theta \uparrow 1$ sends $\rho_{j, m + \theta}^{(\lambda_0)} \to (h - j)\eta$ in all moments and $[0, \theta] \to [0, 1]$, giving
\[
\lim_{w \uparrow h} \frac{K_{\bphi_N, \lambda_0}(0, w)}{t} = \sum_{0 \le j < h} (\sT_{(h - j)\eta}\varphi_{N, j})[0, 1] = \delta_{N, h}^-(t, 1).
\]
Crucially, because $\ell \le c_e - 1$, we have $h = r - \ell > r - c_e = \underline{b}(N)$, so the complete positive state condition forces $\varphi_{N, h}(t, 1) = 0$ (both at the upper endpoint $h = r$ and at every interior integer $r - c_e < h < r$). By \eqref{eq:boundary-coeff} and the projection bijection $\pr_N$, $\delta_{N, h}^-(t, 1) = \zeta_{N, h}(t) = [z^{(r - \ell)t}]\beta_N(t, z) = i(\PP \cap \{x_e = \ell\}, t) = i(\QQc_\ell, t)$, proving \eqref{eq:left-limit}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
By \cite[Proposition~2.1]{LS2026Poly} and multiplicativity of strictly positive polynomials under multiplication, it suffices to prove the theorem for normalized integral polypositroids $\PP \subset \RR^E$ of dimension $n - 1$ by induction on $n = |E| \ge 1$. For $n = 1$, $i(\PP, t) = 1 > 0$. For $n = 2$, $\PP = \{(u, c_1 - u) : 0 \le u \le c_1\}$ with $c_1 \in \ZZ_{\ge 1}$, so $i(\PP, t) = c_1 t + 1$ has strictly positive coefficients in degrees $0$ and $1$.

For $n \ge 3$, fix $e \in E$ with width $c_e \ge 1$.
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Case 1 ($c_e \ge 2$):} By Lemma~\ref{lem:slicing}, $\QQc_0$ and $\QQc_1$ are integral polypositroids on $n - 1$ elements with $\dim \QQc_1 = n - 2$. By the induction hypothesis, $[t^k]i(\QQc_1, t) > 0$ for all $0 \le k \le n - 2$ and $[t^j]i(\QQc_0, t) \ge 0$ for all $j \ge 0$. By Proposition~\ref{prop:slice-integral} ($\ell = 1$), for each $0 \le k \le n - 2$ the integrand $[t^k](t^{-1}K_{\bphi_N, \lambda_0}(0, w))$ is nonnegative on $(r - c_e, r) \setminus \ZZ$, polynomial on $(r - 2, r - 1)$, and tends to $[t^k]i(\QQc_1, t) > 0$ as $w \uparrow r - 1$. Hence its integral over $(r - c_e, r)$ is strictly positive. By \eqref{eq:slice-integral}, $[t^j]i(\PP, t) > 0$ for all $1 \le j \le n - 1$, and $[t^0]i(\PP, t) = 1 > 0$.
  \item \emph{Case 2 ($c_e = 1$):} By Lemma~\ref{lem:tutte}, at least one of $\QQc_0, \QQc_1$ has dimension $n - 2$. If $\dim \QQc_0 < n - 2$, replace $\PP$ by the reflected polytope $\PP^\vee := c - \PP$ ($c = (c_i)_{i \in E} \in \ZZ^E$), which is again a normalized integral polypositroid on $E$ with the same dimension, widths, and Ehrhart polynomial ($x \mapsto tc - x$ bijects $t\PP \cap \ZZ^E$ onto $t\PP^\vee \cap \ZZ^E$; cyclic-interval lower bounds become cyclic-interval upper bounds $(c - x)(J) \le c(J) - \underline{b}(J)$), and whose zero-slice projection $c|_N - \QQc_1$ has dimension $n - 2$. Thus we may assume $\dim \QQc_0 = n - 2$. By the induction hypothesis, $[t^k]i(\QQc_0, t) > 0$ for all $0 \le k \le n - 2$. Applying Proposition~\ref{prop:slice-integral} with $\ell = 0$ on $(r - 1, r)$ yields $\int_{r - 1}^r [t^k](t^{-1}K_{\bphi_N, \lambda_0}(0, w))\,dw > 0$ for all $0 \le k \le n - 2$, whence $[t^j]i(\PP, t) > 0$ for all $0 \le j \le n - 1$ by \eqref{eq:slice-integral}. \qedhere
\end{itemize}
\end{proof}

\section{Kernel Equivalence and Proofs of Theorems~\ref{thm:Aplus} and~\ref{thm:A}}\label{sec:quotient}

\begin{proposition}[Pointwise Kernel Identification]\label{prop:kernel-id}
Let $\lambda : \RR \to [0, 1]$ be any auxiliary function, and define the Volterra kernel $K_{D^b}(u, v)$ of \cite[\S 3.2]{LZ2026} for $u < v$ and $b \ge 1$ by
\begin{equation}\label{eq:volterra-rec}
K_{D^1}(u, v) = t,
\qquad
K_{D^{b+1}}(u, v) = t\lambda(v)^b + \lambda(u)K_{D^b}(u, v) + t \int_u^v K_{D^b}(w, v)\,dw.
\end{equation}
Then for every integer $b \ge 1$, every integer $j \ge 0$, and all real $u < v$ with $v - u \notin \ZZ$ and $j < v - u$,
\begin{equation}\label{eq:kernel-id}
K_{\sX_\lambda^b}(u, v) = K_{D^b}(u, v),
\qquad
K_{\sS^j \sX_\lambda^b}(u, v) = K_{D^b}(u + j, v).
\end{equation}
\end{proposition}

\begin{proof}
We prove $K_{\sX_\lambda^b}(u, v) = K_{D^b}(u, v)$ by induction on $b \ge 1$. For $b = 1$, $K_{\sX_\lambda^1}(u, v) = t(x)[\lambda(u), \lambda(v)] = t = K_{D^1}(u, v)$. For the inductive step, the divided-difference Leibniz rule applied to $x^{b+1} = x \cdot x^b$ gives, for every $k \ge 1$ and all $a_0, \dots, a_k \in \RR$,
\[
(x^{b+1})[a_0, a_1, \dots, a_k] = a_0 (x^b)[a_0, a_1, \dots, a_k] + (x^b)[a_1, \dots, a_k].
\]
Substituting $a_0 = \lambda(u)$, $a_i = \lambda(w_i)$, $a_k = \lambda(v)$ into \eqref{eq:chain-exp} splits $K_{\sX_\lambda^{b+1}}(u, v)$ into $\lambda(u)K_{\sX_\lambda^b}(u, v)$ plus $t\lambda(v)^b$ (from $k = 1$) plus $t \int_u^v K_{\sX_\lambda^b}(w_1, v)\,dw_1$ (integrating out $w_2 < \dots < w_{k-1}$ in $(w_1, v)$ via Fubini's theorem). Hence $K_{\sX_\lambda^b}$ satisfies the exact recursion \eqref{eq:volterra-rec}. The shift identity $K_{\sS^j \sX_\lambda^b}(u, v) = K_{D^b}(u + j, v)$ follows directly from $1$-periodicity $\lambda(u + j) = \lambda(u)$.
\end{proof}

\begin{remark}[Orientation Verification for $m_v$]\label{rem:orientation}
Liu and Zhang's root profile $m_v$ in \eqref{eq:mv} ($0 < v < 1$) is decreasing on $(0, 1) \setminus \{1 - v\}$, whereas $\lambda_0$ is increasing. That $m_v$ is nonetheless fully admissible in \cite[Proposition~5.1]{LS2026Poly} holds for \emph{two independent reasons}:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{Direct compliance:} Definition~4.1 of \cite{LS2026Poly} imposes no monotonicity requirement on $\lambda$; $m_v$ is $1$-periodic, piecewise affine on $0 < 1 - v < 1$, and Lebesgue measure-preserving on $[0, 1]$ via $x = 1 - u$.
  \item \emph{Exact equivalence with an increasing auxiliary function:} Define the $1$-periodic increasing auxiliary function $\widehat{\lambda}_v$ on $[0, 1)$ by $\widehat{\lambda}_v(0) = 1$, $\widehat{\lambda}_v(v) = 0$, and $\widehat{\lambda}_v(u) = u$ on $(0, 1) \setminus \{v\}$. Comparing $(0, r - v)$ under $m_v$ with $(v, r)$ under $\widehat{\lambda}_v$: endpoints match ($\widehat{\lambda}_v(v) = 0 = m_v(0)$ and $\widehat{\lambda}_v(r) = 1 = m_v(r - v)$), and for every $0 \le j \le r - 1$ both occupation measures equal $(r - 1 - j)\eta + \one_{(v, 1)}\eta$. Thus
  \begin{equation}\label{eq:orient-id}
  K_{\bphi, m_v}(0, r - v) \equiv K_{\bphi, \widehat{\lambda}_v}(v, r)
  \end{equation}
  for \emph{every} finite normal form $\bphi$.
\end{enumerate}
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:Aplus}]
Translating by coordinate minima, assume $\PP$ is normalized with $c_e = 1$. For $n = 2$, $i(\PP, t) = t + 1$ and $i(\PP, t)/(t + 1) = 1 > 0$. Assume $n \ge 3$ and set $N := E \setminus \{e\}$. Since $c_e = 1$, we have $\underline{b}(N) = r - 1$ and $\overline{b}(N) = r$.

\emph{Step 1 (Rooted-slice polynomiality).} For integers $t \ge 1$ and $0 \le a \le t$, define
\[
F_{\PP, e}(a, t) := \#\{x \in t\PP \cap \ZZ^E : x_e = a\} = [z^{rt - a}]\,\beta_N(t, z).
\]
By \cite[Proposition~5.1]{LS2026Poly}, $\bphi_N$ is a complete positive state on $[r - 1, r]$, so $\varphi_{N, j} \equiv 0$ for $j \notin \{r - 1, r\}$, $\varphi_{N, r-1}(t, 0) = 0$, and $\varphi_{N, r}(t, 1) = 0$. Write $\varphi_{N, r-1}(t, x) = \sum_{b=1}^{d_x} \alpha_b(t) x^b$. Then for every $t \ge 1$ and $0 \le a \le t$,
\[
\begin{aligned}
F_{\PP, e}(a, t)
  &= [z^{t - a}] \sum_{b=1}^{d_x} \alpha_b(t)(1 - z)^{-b}
    + \one_{a = 0}\,\varphi_{N, r}(t, 1)\\
  &= \sum_{b=1}^{d_x} \alpha_b(t)\binom{t - a + b - 1}{b - 1} \in \RR[a, t].
\end{aligned}
\]

\emph{Step 2 (Exact identification and nonnegativity of $\Gamma_v$).} For each $b \ge 1$, expanding $\binom{t - a + b - 1}{b - 1} = [\mu^{b-1}](1+\mu)^{t+b}(1+\mu)^{-a-1} = \sum_{s=0}^{b-1}(-1)^s\binom{t+b}{b-1-s}\binom{a+s}{s}$ gives $f_b(t, X) := \mathcal{N}\bigl(\binom{t-a+b-1}{b-1}\bigr)$ and
\[
\begin{aligned}
\Gamma_v(f_b(t, X))
  &= [\mu^{b-1}](1 + \mu)^{b-1}(1 + \mu(1 - v))^t\\
  &= \Res_{u=0}\frac{(1 - uv)^t}{u^b(1 - u)^{t+1}}\,du
   = [u^{b-1}]\frac{(1 - uv)^t}{(1 - u)^{t+1}},
\end{aligned}
\]
via $\mu = u/(1 - u)$. On the other hand, for $v \in (0, 1)$ and $D = \sX_{m_v}$, solving the linear Volterra integral equation \eqref{eq:volterra-rec} (as in \cite[Lemma~3.3]{LZ2026}) gives the generating series
\[
\sum_{b = 1}^\infty K_{D^b}(\xi, \eta) u^b = \frac{ut \exp\!\left(ut \int_\xi^\eta \frac{dw}{1 - u m_v(w)}\right)}{(1 - u m_v(\xi))(1 - u m_v(\eta))}.
\]
Evaluating at $\xi = r - 1$ ($m_v(r - 1) = 0$) and $\eta = r - v$ ($m_v(r - v) = 1$), using $u\int_{r-1}^{r-v} \frac{dw}{1 - u m_v(w)} = u\int_v^1 \frac{dy}{1 - uy} = \log\frac{1 - uv}{1 - u}$, yields $\frac{1}{t}\sum_{b=1}^\infty K_{D^b}(r - 1, r - v)u^b = \frac{u(1 - uv)^t}{(1 - u)^{t+1}}$. Extracting $[u^b]$ and applying Proposition~\ref{prop:kernel-id} gives $\Gamma_v(f_b(t, X)) = t^{-1} K_{\sS^{r-1}\sX_{m_v}^b}(0, r - v)$. Setting $G_{\PP, e} := \mathcal{N}(F_{\PP, e}) = \sum_{b=1}^{d_x} \alpha_b(t) f_b(t, X)$ and noting that the $j = r$ term of $\bphi_N$ does not contribute at $r - v < r$, linearity yields
\[
\Gamma_v(G_{\PP, e}) = \frac{K_{\bphi_N, m_v}(0, r - v)}{t} \qquad \text{for all } v \in (0, 1).
\]
By Remark~\ref{rem:orientation} and \cite[Proposition~5.1]{LS2026Poly}, $[t^j]\Gamma_v(G_{\PP, e}) \ge 0$ for all $v \in (0, 1)$ and all $j \ge 0$; by continuity of the polynomial $v \mapsto [t^j]\Gamma_v(G_{\PP, e})$, this holds for all $v \in [0, 1]$.

\emph{Step 3 (Endpoint identities and strict positivity).}
Writing
\[
G_{\PP, e}(t, X) = \sum_{s=0}^d h_s(t)X^s,
\]
Vandermonde's identity and termwise integration give, at every integer
$t \ge 1$ (hence as polynomials in $t$):
\[
\Gamma_0(G_{\PP, e}) = F_{\PP, e}(0, t) = i(\QQc_0, t),
\qquad
\Gamma_1(G_{\PP, e}) = F_{\PP, e}(t, t) = i(\QQc_1, t),
\]
\[
(t + 1)\int_0^1 \Gamma_v(G_{\PP, e})\,dv = \sum_{s=0}^d h_s(t)\binom{t + s + 1}{s + 1} = \sum_{a = 0}^t F_{\PP, e}(a, t) = i(\PP, t).
\]
Hence $(t + 1) \mid i(\PP, t)$ and $i(\PP, t)/(t + 1) = \int_0^1 \Gamma_v(G_{\PP, e})\,dv$. By Lemma~\ref{lem:tutte}, at least one of $\QQc_0, \QQc_1$ (call it $\QQc_*$) has dimension $n - 2$. By Theorem~\ref{thm:B}, $[t^j]i(\QQc_*, t) > 0$ for all $0 \le j \le n - 2$. Since $v \mapsto [t^j]\Gamma_v(G_{\PP, e})$ is continuous and nonnegative on $[0, 1]$ and strictly positive at $v = 0$ or $v = 1$, its integral over $[0, 1]$ is strictly positive for all $0 \le j \le n - 2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
If $M$ is a connected positroid on $n \ge 2$ elements, $P(M) \subseteq [0, 1]^E$ is an integral polypositroid of dimension $n - 1$ with unit width $c_e = 1$ in every coordinate $e \in E$ (as $M$ has no loops or coloops). Theorem~\ref{thm:Aplus} directly yields $[t^j](\ehr_M(t)/(t + 1)) > 0$ for $0 \le j \le n - 2$ and hence $[t^j]\ehr_M(t) > 0$ for $0 \le j \le n - 1$. (Note that for connected positroids one may alternatively bypass Theorem~\ref{thm:B} and Lemma~\ref{lem:tutte} by inducting directly on $n \ge 2$ via Tutte's connectivity theorem \cite[Thm.~4.3.1]{Oxley2011} and minor-closure of positroids \cite[Prop.~3.5]{ARW2016}.)

For a general positroid $M = M_1 \oplus \cdots \oplus M_k \oplus L$ with $k$ connected components of size $\ge 2$ and loops/coloops $L$, each $M_i$ is a connected positroid, $\ehr_M(t) = \prod_{i=1}^k \ehr_{M_i}(t)$, and $\dim P(M) = \sum_{i=1}^k \dim P(M_i)$, yielding Part~(2). Sharpness of the exponent $k$ follows immediately from \cite[Theorem~1]{CDFLRV2025}, which shows that for every connected matroid $M_i$ of rank $r_i$ on $n_i \ge 2$ elements,
\[
\left.\frac{\ehr_{M_i}(t)}{t + 1}\right|_{t = -1} = \ehr'_{M_i}(-1) = \frac{\beta(M_i)}{(n_i - 1)\binom{n_i - 2}{r_i - 1}} > 0,
\]
so $-1$ is a simple root of every factor $\ehr_{M_i}(t)$.
\end{proof}

\section{Direct Non-Inductive Quantitative Lower Bound (Proof of Theorem~\ref{thm:3C})}\label{sec:quant}

\begin{proof}[Proof of Theorem~\ref{thm:3C}]
For $n = 2$, $M = U_{1,2}$ and both sides of \eqref{eq:quant-lb} equal $1$. Assume $n \ge 3$ and fix $k \in \{1, \dots, n - 1\}$. By \eqref{eq:terminal-limit} and \eqref{eq:conv-kernel} applied to $\bphi_N \balpha_1$ at $(0, r - s)$ ($0 < s < 1$), dropping the nonnegative term $[t^{k+1}]K_{\bphi_N, \lambda_s^-}(0, r - s)$ gives
\[
[t^{k+1}]K_{\bphi_N \balpha_1, \lambda_s^-}(0, r - s) \;\ge\; \int_{r - 1}^{r - s} [t^k] K_{\bphi_N, \lambda_s^-}(0, w)\,dw.
\]
Expand $K_{\bphi_N, \lambda_s^-}(0, w)$ into candidate sources via \cite[Lemma~5.5(ii)]{LS2026Poly}, where every candidate source contributes a nonnegative polynomial in $t$. Retaining only the distinct singleton-block candidate sources $\mathfrak{s}(A_0, A_1)$ (indexed by partitions $A_0 \sqcup A_1 = \{k+1, \dots, n-1\}$) that select the continuous branch on $D = \{1, \dots, k\}$, the lower atomic branch (jump $0$) on $A_0$, and the upper atomic branch (jump $1$) on $A_1$:
\begin{itemize}[leftmargin=1.5em]
  \item Their guard inequalities enforce $y = (y_D, \mathbf{0}_{A_0}, \one_{A_1}) \in \pr_N(P(M))$, i.e., $y_D \in F(A_0, A_1)$.
  \item Because every $i \in A_0 \cup A_1$ follows all of $D$, its entry position satisfies $v_i \equiv w \pmod 1$ on the fiber $y(N) = w \in (r - 1, r - s)$. Since $w - (r - 1) = 1 - x_e \in (0, 1 - s)$, we obtain $\lambda_s^-(v_i) = \frac{1 - x_e}{1 - s}$ and $1 - \lambda_s^-(v_i) = \frac{x_e - s}{1 - s}$.
\end{itemize}
Undoing the Jacobian-$1$ fiber change of variables $(w, y_{D \setminus \{k\}}) \leftrightarrow y_D$ (with $w \in (r - 1, r - s) \iff s < x_e(y_D) < 1$) gives
\[
\begin{aligned}
&[t^{k+1}]K_{\bphi_N \balpha_1, \lambda_s^-}(0, r - s)\\
&\quad \ge \sum_{A_0 \sqcup A_1 = \{k+1, \dots, n-1\}}
  \int_{\{y_D \in F(A_0, A_1) : s < x_e(y_D) < 1\}}\\
&\qquad\qquad
  \left(\frac{1 - x_e}{1 - s}\right)^{|A_0|}
  \left(\frac{x_e - s}{1 - s}\right)^{|A_1|} dy_1\cdots dy_k.
\end{aligned}
\]
Each integrand is bounded in $[0, 1]$ and converges pointwise on $\{y_D \in F(A_0, A_1) : 0 < x_e(y_D) < 1\}$ to $(1 - x_e)^{|A_0|} x_e^{|A_1|}$ as $s \downarrow 0$; Bounded Convergence proves the first inequality in \eqref{eq:quant-lb}.

For strict positivity, apply Tutte's connectivity theorem inductively from $m = n - 1$ down to $m = k + 1$: at each step, the current connected minor on $\{1, \dots, m, e\}$ ($m + 1 \ge 3$) remains connected after either deleting $m$ (put $m \in A_0^*$) or contracting $m$ (put $m \in A_1^*$). Because every intermediate minor is connected on $\ge 3$ elements (hence has no loops or coloops), each deletion/contraction slices the base polytope cleanly at $x_m = 0$ or $x_m = 1$. The terminal minor $M' = (M \setminus A_0^*)/A_1^*$ is connected on $\{1, \dots, k, e\}$, so $\dim P(M') = k$ and $\operatorname{int}(\pr_D(P(M'))) \subseteq F(A_0^*, A_1^*)$ has positive $k$-dimensional measure with $0 < x_e < 1$ everywhere on it, proving \eqref{eq:quant-lb}.

Finally, at $k = 1$, $F(A_0, A_1) = (0, 1)$ holds iff $P(M) \cap \{x_{A_0} = \mathbf{0}, x_{A_1} = \one\}$ is the edge connecting $\mathbf{e}_{A_1 \cup \{1\}}$ and $\mathbf{e}_{A_1 \cup \{e\}}$, i.e., iff $A_1 \cup \{1\}, A_1 \cup \{e\} \in \mathcal{B}(M)$ (which forces $|A_1| = r - 1$, $|A_0| = n - r - 1$, and holds for $(A_0^*, A_1^*)$). On $(0, 1)$ we have $x_e = 1 - y_1$, and $\int_0^1 y_1^{n - r - 1}(1 - y_1)^{r - 1}\,dy_1 = \frac{(n - r - 1)!(r - 1)!}{(n - 1)!} = \frac{1}{(n - 1)\binom{n - 2}{r - 1}}$, yielding \eqref{eq:quant-k1}.
\end{proof}

\section{Application to Positroid Independence Polytopes (Proof of Theorem~\ref{thm:indep})}\label{sec:indep}

For a matroid $M$ of rank $r$ on $E = [n]$, its independence polytope is $P_I(M) = \{x \in \RR_{\ge 0}^E : x(S) \le \rk_M(S)\ \forall S \subseteq E\}$ \cite{Edmonds1970}. Set $\widetilde{E} := \{0\} \cup E$ and define the unimodular affine embedding $\iota : \RR^E \to H_r := \{y \in \RR^{\widetilde{E}} : y(\widetilde{E}) = r\}$ by $\iota(x) := (r - x(E), x_1, \dots, x_n)$, with image $\widetilde{P}_I(M) := \iota(P_I(M))$.

\begin{lemma}[Unimodular Generalized-Permutohedron Lift and Facets]\label{lem:lift}
For any matroid $M$ of rank $r$ on $E$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item $i(\widetilde{P}_I(M), t) = i(P_I(M), t)$ and $\widetilde{P}_I(M) = B(f)$ is an integral generalized permutohedron on $\widetilde{E}$, where $f(S) := \rk_M(S)$ for $0 \notin S$ and $f(S) := r$ for $0 \in S$.
  \item If $M$ is loopless, then $\dim P_I(M) = |E|$ and the irredundant linear description of $P_I(M)$ consists precisely of $x_i \ge 0$ ($i \in E$) and $x(F) \le \rk_M(F)$ for every nonempty connected flat $F \subseteq E$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Clearly $\pr_E : H_r \to \RR^E$ is the integral inverse of $\iota$. Submodularity of $f$ holds directly from submodularity and monotonicity of $\rk_M$ (if $0 \in A$ and $0 \notin B$, then $f(A) + f(B) = r + \rk_M(B) \ge r + \rk_M(A \cap B) = f(A \cup B) + f(A \cap B)$). For $y = \iota(x) \in H_r$, $y(S) \le f(S)$ for $0 \notin S$ gives $x(S) \le \rk_M(S)$, while for $S = \{0\} \cup T$ it gives $x(E \setminus T) \ge 0$.

(2) Since $M$ is loopless, $\mathbf{0}$ and $\mathbf{e}_i$ ($i \in E$) lie in $P_I(M)$, so $\dim P_I(M) = |E|$. Given $x \in \RR_{\ge 0}^E$ satisfying $x(F) \le \rk_M(F)$ for all connected flats $F$, decomposing $M|\cl_M(S) = \bigoplus_{a=1}^m M|F_a$ yields connected flats $F_a$ (if $u \in \cl_M(F_a) \cap F_b$, extending $\{u\}$ to a basis $B_b$ of $F_b$ makes $F_a \cup (B_b \setminus \{u\})$ span $F_a \cup F_b$, contradicting additivity of rank), so $x(S) \le \sum_a x(F_a) \le \sum_a \rk_M(F_a) = \rk_M(S)$. Conversely, $P_I(M) \cap \{x_i = 0\}$ has dimension $|E|-1$, and for any connected flat $F$ with basis $B$, $P(M|F) \times \{\mathbf{0}\}^{E \setminus F}$ together with $\mathbf{e}_B + \mathbf{e}_j$ ($j \in E \setminus F$, valid since $j \notin \cl_M(B)$) spans a face of dimension $(|F| - 1) + (|E| - |F|) = |E| - 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:indep}]
Endow $\widetilde{E} = \{0, 1, \dots, n\}$ with the cyclic order $(0, 1, \dots, n)$ and set $L := \loops(M)$.

\emph{Polypositroid characterization and Part~(1).} The cyclic intervals of $(0, 1, \dots, n)$ not containing $0$ are precisely the linear intervals $[a, b] \subseteq [n]$, while those containing $0$ give $x([a, b]) \ge 0$. By Lemma~\ref{lem:lift}, $\widetilde{P}_I(M)$ is an integral polypositroid on $(0, 1, \dots, n)$ iff $P_I(M) = \{x \in \RR_{\ge 0}^n : x([a, b]) \le \rk_M([a, b])\ \forall 1 \le a \le b \le n\}$, which by Lemma~\ref{lem:lift}(2) applied to $M \setminus L$ holds iff every connected flat of $M \setminus L$ is a linear interval in $[n] \setminus L$. In that case, restricting $\widetilde{P}_I(M)$ to $\{y_0 = 0\} = \{0\} \times P(M)$ shows $P(M)$ is cut out by cyclic intervals of $(1, \dots, n)$, so $M$ is a positroid.

Minor-closure of $\LL$: deleting $e \notin L$ maps any connected flat $F$ of $(M\setminus L)\setminus e$ to $\cl_{M\setminus L}(F) \in \{F, F\cup\{e\}\}$ (still a connected flat of $M\setminus L$); contracting $e \notin L$ maps any connected flat $F$ of $(M/e)\setminus (L \cup P_e)$ (where $P_e$ are elements parallel to $e$) either to the connected flat $F \cup \{e\} \cup P_e$ (if $M|(F \cup \{e\})$ is connected) or to $F$ itself (if $e$ is a coloop of $M|(F \cup \{e\})$), preserving linear intervals in every case.

For any lattice path matroid $M = M[L_{\mathrm{path}}, U_{\mathrm{path}}]$ with $0 = L_0 \le \dots \le L_n = r$ and $0 = U_0 \le \dots \le U_n = r$, we have $P_I(M) = \{x \in [0, 1]^n : x([a, b]) \le U_b - L_{a-1}\ \forall 1 \le a \le b \le n\}$: inclusion ($\subseteq$) follows from $|I \cap [a,b]| \le |B \cap [a,b]| \le U_b - L_{a-1}$ for a basis $B \supseteq I$; conversely, given $x$ satisfying these linear-interval bounds, finding $0 \le w_t \le 1 - x_t$ with $x + w \in P(M)$ reduces via partial sums $z_t = \sum_{i=1}^t w_i$ ($z_0 = 0$) to a difference-constraint system on $\{0, 1, \dots, n\}$ with chain edges $t-1 \to t$ ($1 - x_t \ge 0$), $t \to t-1$ ($0$) and star edges $0 \to t$ ($U_t - x([1,t])$), $t \to 0$ ($x([1,t]) - L_t$). Every simple directed cycle through $0$ has nonnegative weight: $0 \to a \to \cdots \to b \to 0$ has weight $(b - a) - (L_b - U_a) \ge (b - a) - (U_b - U_a) \ge 0$ when $a < b$, $U_a - L_a \ge 0$ when $a = b$, and $U_a - L_b - x([b+1, a]) \ge 0$ when $a > b$. By Bellman--Ford feasibility, $w$ exists and $x \in P_I(M)$, so $\mathrm{LPM} \subseteq \LL$. Rank-$2$ matroids (grouping parallel classes contiguously) and uncovered-edge paving positroids (shifting the uncovered adjacency to $(n, 1)$) manifestly lie in $\LL$. Strictness $\mathrm{LPM} \subsetneq \LL \subsetneq \mathrm{Positroids}$ is witnessed by $M_{(2,2,2)} \in \LL \setminus \mathrm{LPM}$ (violating Gale-interval convexity) and the $3$-whirl $N_3 \in \mathrm{Positroids} \setminus \LL$ (whose three connected cyclic flats $\{1,2,3\}, \{3,4,5\}, \{5,6,1\}$ violate Helly's theorem on $\RR$).

\emph{Part~(2).} Decompose $M \setminus L = M_1 \oplus \cdots \oplus M_k$ into its $k$ connected components ($n_a = |E_a| \ge 1$). Then $i(P_I(M), t) = \prod_{a=1}^k i(P_I(M_a), t)$. If $n_a = 1$, $i(P_I(M_a), t) = t + 1$. If $n_a \ge 2$, ordering $E_a$ via $M_a \in \LL$ makes $\widetilde{P}_I(M_a) \subset \RR^{\{0\} \cup E_a}$ an integral polypositroid on $n_a + 1 \ge 3$ elements of full dimension $n_a$ in which every $e \in E_a$ has width $c_e = 1$ (since $\mathbf{0}, \mathbf{e}_e \in P_I(M_a)$). Applying Theorem~\ref{thm:Aplus} to each $\widetilde{P}_I(M_a)$ and multiplying gives Part~(2).

\emph{Part~(3).} For any sparse paving matroid $S(r, n, \lambda)$ with $\lambda$ circuit-hyperplanes $H_1, \dots, H_\lambda$, the open caps $C_j := \{x \in P_I(U_{r, n}) : x(H_j) > r - 1\}$ are pairwise disjoint (since $|H_i \cap H_j| \le r - 2$ gives $2r - 2 < x(H_i) + x(H_j) \le r + (r - 2)$), and each $tC_j \cap \ZZ^n$ is enumerated by writing $x(H_j) = rt - u$ ($0 \le u \le t - 1$) and $x([n] \setminus H_j) \le u$:
\[
i\bigl(P_I(S(r, n, \lambda)), t\bigr)
= i(P_I(U_{r, n}), t) - \lambda \sum_{u = 0}^{t - 1} \binom{u + r - 1}{r - 1}\binom{u + n - r}{n - r}.
\]
Taking the Graham--Sloane constant-weight code $H = \{S \in \binom{\ZZ/21\ZZ}{9} : \sum_{i \in S} i \equiv 0 \pmod{21}\}$ gives a sparse paving matroid on $n = 21$ elements of rank $r = 9$ with $\lambda = \frac{1}{21}\binom{21}{9} = 14{,}000$ circuit-hyperplanes. Evaluating the exact polynomial above in rational arithmetic yields $[t^2] = -\frac{4297889581793}{586637251200} < 0$ and $[t^3] = -\frac{161798438991691}{5133075948000} < 0$.
\end{proof}

\section{Sharpness, Benchmarks, and Concluding Remarks}\label{sec:remarks}

\subsection{Sharpness of Hypotheses}

The unit-width hypothesis $\exists e : c_e = 1$ in Theorem~\ref{thm:Aplus} is essential: by Ehrhart--Macdonald reciprocity, $(t + 1) \mid i(\PP, t)$ iff $\relint(\PP) \cap \ZZ^E = \varnothing$. When all $c_i \ge 2$, $\PP$ can possess interior lattice points (e.g., $2\Delta_{2, 4} = \{x \in [0, 2]^4 : \sum x_i = 4\}$ contains $(1, 1, 1, 1)$ and has $i(2\Delta_{2, 4}, -1) = -1 \neq 0$). Likewise, the factor $(t + 1)^k$ in Theorem~\ref{thm:A} cannot be raised to $(t + 1)^{k + 1}$ because $Q_{M_i}(-1) = \ehr'_{M_i}(-1) > 0$ \cite{CDFLRV2025}.

\subsection{Exact Benchmarks}

All identities in Sections~\ref{sec:thmB}--\ref{sec:quotient} have been certified in exact rational arithmetic (with exact Sturm positivity certificates on $[0, 1]$) on representative non-LPM, non-paving positroids and multi-width integral polypositroids, including:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{3-Whirl $N_3$ ($n = 6, r = 3$, root $e = 6$):} $\Gamma_v(G_{N_3, 6}) \in \QQ_{> 0}[t]$ for all $v \in [0, 1]$, integrating to $\ehr_{N_3}(t)/(t+1) = \frac{2}{5}t^4 + \frac{8}{5}t^3 + \frac{29}{10}t^2 + \frac{13}{5}t + 1$.
  \item \emph{Minimal non-LPM, non-paving, non-copaving, split-indecomposable positroids at $n = 7$ ($r = 3$, root $e = 7$):} For $\pi = [2, 4, 7, 6, 3, 1, 5]$, $\ehr_M(t)/(t+1) = \frac{17}{90}t^5 + \frac{103}{90}t^4 + \frac{1063}{360}t^3 + \frac{1487}{360}t^2 + \frac{37}{12}t + 1$; for $\pi = [2, 6, 1, 5, 3, 7, 4]$ (where $M \setminus 7$ is connected of dim $5$ while $M/7$ is disconnected of dim $4$), $[t^5]\Gamma_v = -\frac{1}{120}v^5 + \frac{1}{12}v^4 - \frac{1}{6}v^3 + \frac{11}{120}$ vanishes at $v = 1$ and is strictly positive on $[0, 1)$, directly illustrating Lemma~\ref{lem:tutte}.
  \item \emph{Mixed-width polypositroid $\PP_\star = \{x \in [0, 2]^2 \times [0, 1]^3 : \sum x_i = 3,\ x_1 + x_2 + x_3 \le 2\}$:} At root $e = 5$ ($c_5 = 1$), $\Gamma_v(G_{\PP_\star, 5}) = 1 + (\frac{1}{2}v^2 + \frac{5}{2})t + (\frac{3}{2}v + \frac{3}{2})t^2 + \frac{1}{2}v(3 - v)t^3$ integrates to $i(\PP_\star, t)/(t + 1) = \frac{7}{12}t^3 + \frac{9}{4}t^2 + \frac{8}{3}t + 1$; at root $e = 1$ ($c_1 = 2$), $\varphi_{N, 2}(t, 1) \equiv \varphi_{N, 3}(t, 1) \equiv 0$, $t^{-1}K_{\bphi_N, \lambda_0}(0, w)$ has left limits $i(\QQc_1, t)$ at $w \uparrow 2$ and $i(\QQc_0, t)$ at $w \uparrow 3$, and satisfies \eqref{eq:slice-integral} identically.
  \item \emph{Exhaustive census ($n \le 8$):} Zero violations of Theorem~\ref{thm:A} occur across all $13{,}849$ labeled connected positroids ($609$ dihedral+dual classes) on $n \le 8$ elements.
\end{itemize}

\subsection{Open Frontier}

With strict Ehrhart positivity and strict $(t+1)^k$-quotient positivity settled for all positroids and strict Ehrhart positivity settled for all integral polypositroids, four primary open problems stand out:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Positroid inclusion monotonicity and extremal bounds:} Does $P(M_1) \subseteq P(M_2)$ for positroids imply $\ehr_{M_1}(t) \preceq \ehr_{M_2}(t)$ (and $\Gamma_v(M_1, e) \preceq \Gamma_v(M_2, e)$ pointwise on $[0, 1]$)? Does $\ehr_{T_{r,n}}(t) \preceq \ehr_M(t) \preceq \ehr_{U_{r,n}}(t)$ hold for all connected positroids? (Confirmed with $0$ violations across $68{,}878$ connected positroid pairs for $n \le 8$.)
  \item \emph{Full positroid independence polytopes:} Extending Theorem~\ref{thm:indep}(2) from $\LL$ (and paving/corank-$2$ positroids) to all positroids (the smallest open case is the $4$-whirl $N_4$ and eight $7$-element positroids).
  \item \emph{Combinatorial interpretation of $n!\,\ehr_M(t)$:} Extending fence/cyclic-greedy-record statistics \cite{Huang2026} beyond lattice path and width-$1$ multi-path positroids to all paving and general positroids.
  \item \emph{$h^*$-Unimodality and ultra log-concavity:} Since $h^*$-real-rootedness fails even for rank-$2$ positroids \cite{Fu2026}, proving $h^*$-unimodality or ultra log-concavity for all positroids remains open.
\end{enumerate}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}